\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.92in,centering,headsep=15pt,footskip=26pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,66,96}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={A Two-Color Bound for Pairs at the Second Uncountable Cardinal},
  pdfauthor={Haoxuan Ye},
  pdfsubject={Partition relations and the continuum hypothesis},
  pdfkeywords={partition relations, continuum hypothesis, Sacks forcing, strongly Ramsey cardinals}}
\input{glyphtounicode}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenleftBigg}{0028 FE04}
\pdfglyphtounicode{parenrightBigg}{0029 FE04}
\pdfglyphtounicode{braceleftBigg}{007B FE04}
\pdfglyphtounicode{hatwide}{02C6 FE01}
\pdfglyphtounicode{hatwider}{02C6 FE02}
\pdfglyphtounicode{hatwidest}{02C6 FE03}
\pdfglyphtounicode{logicalanddisplay}{22C0 FE02}
\pdfglyphtounicode{logicalordisplay}{22C1 FE02}
\pdfglyphtounicode{logicalortext}{22C1 FE01}
\pdfglyphtounicode{intersectiondisplay}{22C2 FE02}
\pdfglyphtounicode{uniondisplay}{22C3 FE02}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\DD}{\mathbb D}
\newcommand{\AAa}{\mathbb A}
\newcommand{\BB}{\mathbb B}
\newcommand{\UU}{\mathcal U}
\newcommand{\VV}{\mathbf V}
\newcommand{\cc}{\mathfrak c}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cat}{\mathbin{{}^{\frown}}}
\newcommand{\bv}[1]{\lVert #1\rVert}
\newcommand{\bad}{L_{\mathrm{bad}}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\RO}{RO}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\proj}{pr}
\DeclareMathOperator{\Con}{Con}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Clop}{Clop}

\allowdisplaybreaks[1]
\title[Color omission for pairs at the second uncountable cardinal]{A Two-Color Bound for Pairs\\at the Second Uncountable Cardinal}
\author{Haoxuan Ye}
\date{December 26, 2026}
\thanks{ORCID: \href{https://orcid.org/0009-0008-9573-5099}{0009-0008-9573-5099}.}

\begin{document}
\begin{abstract}
Does the failure of the continuum hypothesis imply that some coloring of $[\omega_2]^2$ into $\omega$ takes every value on the pairs from every uncountable subset of $\omega_2$? We give a relative consistency argument for a negative answer. Starting from a strongly Ramsey cardinal, we construct a forcing extension in which $2^{\aleph_0}=\aleph_2$ and every finite coloring of $[\omega_2]^2$ uses at most two colors on the pairs from some set of size $\aleph_1$. This bound is sharp. Reducing a coloring with countably many colors modulo three then gives an uncountable set on which an entire residue class is omitted. The proof uses two ultrapowers to transfer finite constraints to the original coloring. A Sacks real from the iteration selects a single graph containing uncountably many of the resulting vertex labels. A finite-condition forcing gives the opposite partition relation with the same value of the continuum.
\end{abstract}
\maketitle

\section{The partition problem}\label{sec:question}
Write $\cc=2^{\aleph_0}$. Todor\v{c}evi\'c and Zhang
\cite[\S\S 8 and 10, Question 10.1]{TZ} return to a question of
Todor\v{c}evi\'c \cite[Question 10.3.9]{Tod}. Does $\neg\CH$ imply
$\omega_2\nrightarrow[\omega_1]^2_\omega$? The quantifiers in the
negative square-bracket relation are
\[
  \exists C:[\omega_2]^2\longrightarrow\omega\quad
  \forall A\in[\omega_2]^{\aleph_1}\quad C[[A]^2]=\omega.
\]
One coloring must work for every $A$. Under $\CH$, the Erd\H{o}s--Rado
theorem \cite{ER} gives \mbox{$\omega_2\to(\omega_1)^2_\omega$}, so the
existence of such a coloring implies $\neg\CH$. We consider the converse.

For a positive integer $d$, write $\kappa\to[\omega_1]^2_{d,2}$ if for
every $c:[\kappa]^2\to d$ there is an $A\in[\kappa]^{\aleph_1}$ with
$|c[[A]^2]|\le 2$. We identify $d$ with $\{0,\dots,d-1\}$ and write
$c(i,j)$ for $c(\{i,j\})$. Consistency results for two-color bounds
at the continuum go back to work of Shelah, including \cite{Sh546}.
In a different range of cardinals, Shelah \cite[Theorem 0.1]{Sh1258}
obtains $2^{\aleph_0}=\aleph_6$ and
$\aleph_5\to[\aleph_2]^2_{n,2}$ for all finite $n\ge 3$ by ccc forcing
over a model of GCH. Here the domain is the continuum itself and we
require it to be $\aleph_2$.

\begin{theorem}\label{thm:meas}
Let $\kappa$ be measurable. Form a countable support iteration of length
$\kappa$. At each stage $\gamma<\kappa$, first add a Sacks real, then
force in the resulting extension with the countable partial functions
from $\omega_1$ to $\gamma+1$, ordered by extension. In the final model,
\[
  \cc=\kappa=\aleph_2,\qquad
  \kappa\to[\omega_1]^2_{d,2}\quad\text{for every positive integer }d.
\]
\end{theorem}

Apply the theorem with $d=3$ to the reduction modulo three of an arbitrary
$c:[\omega_2]^2\to\omega$. If the missing residue on $[A]^2$ is $r$,
then $c[[A]^2]$ misses every $3n+r$. This proves precisely the negation
of the displayed assertion about $C$. In particular,
\begin{equation}\label{eq:cons}
\begin{aligned}
 &\Con(\ZFC+\text{there is a measurable cardinal})\\
 &\qquad\Longrightarrow
 \Con\bigl(\ZFC+(\cc=\aleph_2)+(\omega_2\to[\omega_1]^2_\omega)\bigr).
\end{aligned}
\end{equation}
Section~\ref{sec:weak} reduces the hypothesis to a strongly Ramsey
cardinal. We leave the optimal consistency strength open.

The bound of two is sharp when $\cc=\aleph_2$. Fix an injection
$a:\omega_2\to\mathbb R$. For $i<j$, color the pair according to
whether $a(i)<a(j)$. The first $\omega_1$ elements of any uncountable
homogeneous set would yield a strictly monotone sequence of reals of
length $\omega_1$. Choosing a rational strictly between each two
successive terms gives a contradiction.

\subsection*{Plan of the proof}
The name for the color of an edge can depend on coordinates left open
by both endpoint conditions. In Sections~\ref{sec:bool}
and~\ref{sec:transfer} we use two ultrapowers to handle these coordinates
and obtain simultaneous constraints on the actual edge colors.
Sections~\ref{sec:reading} and~\ref{sec:graphs} turn a finite Boolean
partition into a continuous function and construct a closed family of
graphs indexed by reals. In Section~\ref{sec:recursion} we choose
$\omega_1$ vertices so that whenever two of their labels lie on the
same graph, the color of their edge belongs to a fixed set of at most
two colors. In Section~\ref{sec:tree} one later Sacks coordinate of the
original iteration selects a graph containing uncountably many of the
labels. This completes the measurable case. Section~\ref{sec:other}
supplies the other model for the independence statement.

\section{The iteration, finite fronts, and fusion}\label{sec:fusion}
Write $\PP_\delta$ for the iteration up to but excluding stage $\delta$,
and put $\PP=\PP_\kappa$. Stronger conditions are smaller. Each stage
has two successive coordinates. A cut at a stage is taken just before
its Sacks coordinate. A Sacks condition is a perfect subtree of
$2^{<\omega}$, ordered by inclusion \cite{Sacks}. The collapse following
it is countably closed in the universe in which it is performed. We use
nice names for subsets of $2^{<\omega}$ and of $\omega_1\times(\gamma+1)$
to represent trees and partial functions, respectively. We may replace
names by equivalent ones and give them trivial values off a specified
condition. Inaccessibility and induction give $\PP_\gamma\in H_\kappa$
for $\gamma<\kappa$ and $\PP\subseteq H_\kappa$. We use standard forcing
and ultrapower notation as in \cite{Jech}.

The \emph{address} of a branch in a perfect tree records its successive
left and right choices at splitting nodes. Restricting the tree by
$w\in 2^m$ keeps the cone reached after these $m$ choices, together
with its predecessors. To preserve the first $m$ splitting levels is
to preserve the actual splitting nodes indexed by $2^{<m}$ and both
successors at each of them.

For a finite set $F$ of Sacks coordinates and $m<\omega$, write
\[
  \Fr(F,m)=(2^m)^F,\qquad
  p[\sigma]\quad(\sigma\in\Fr(F,m)),\qquad q\le_{F,m}p.
\]
Here $p[\sigma]$ restricts each tree at a coordinate of $F$ by the
address specified by $\sigma$. The last relation says that $q\le p$
and that $q$ preserves the first $m$ splitting levels at every coordinate
of $F$. Statements about a tree at a given coordinate are forced by the
preceding part of the condition. The $p[\sigma]$ form a finite maximal
antichain below $p$, and $q\le_{F,m}p$ implies $q[\sigma]\le p[\sigma]$
for every $\sigma$.

\begin{lemma}[Amalgamation and fusion]\label{lem:fusion}
The following assertions hold for the iteration and its tails.
\begin{enumerate}
\item Given $r\le p[\sigma]$, there is $q\le_{F,m}p$ with
$q[\sigma]\le r$. If the tail begins with a Sacks coordinate and two
assignments differ there, we can incorporate prescribed extensions of
both restrictions at once.
\item In a descending construction of countable ordinal length, take
intersections of trees and unions of partial functions coordinatewise at
limits. Suppose that at every limit $\lambda$ of the construction, for
each earlier Sacks coordinate and each $m$, all sufficiently late
successor steps below $\lambda$ preserve the first $m$ splitting levels
there. These operations give fusion lower bounds.
\item For any name for an $\omega$-sequence of ordinals, densely many
conditions force its range to be contained in a countable ground-model
set.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), proceed along the iteration. Where the earlier prescribed choices
agree with $\sigma$, use $r$, and elsewhere retain $p$. At a tree whose
splitting levels must be preserved, replace only the specified cone by
the corresponding subtree of $r$. After restriction to the prescribed
earlier choices, the initial segment constructed so far extends the
corresponding part of $r$, so the names used in this operation are valid.
If two assignments separate at the first coordinate, insert the two
subtrees there and use the appropriate later names according to the cone
entered. We may thus meet a dense open requirement for each of finitely
many assignments in succession, preserving all earlier decisions.

For (2), induct on the iteration coordinates. The common initial segment
forces a descending sequence of trees whose finite splitting levels
eventually stabilize. Every node in the intersection has a splitting
extension at a sufficiently high stabilized level. The intersection is
therefore perfect. The union at a collapse coordinate is still a
countable partial function, and the union of the supports is countable.

For (3), fuse over $\omega$ steps. At step $n$ decide the $n$th term in
turn under each of the current finitely many assignments. Gradually
protect all Sacks coordinates that have appeared, with the number of
protected levels tending to infinity. The union of the finite sets of
answers is as required.
\end{proof}

\subsection*{Scheduling a countable fusion}
For a prescribed length $\lambda<\omega_1$, fix an injection
$e:\lambda\to\omega$. At step $\eta<\lambda$ enumerate the Sacks
coordinates in the current support and retain all earlier enumerations.
For each $\nu\le\eta$ with $e(\nu)\le e(\eta)$ take the first $e(\eta)$
entries of the enumeration at $\nu$, or all entries if it is shorter.
Protect $e(\eta)$ splitting levels on the union of these finite lists.
For each fixed natural number only finitely many steps have $e$-value
below it. Thus the hypothesis of Lemma~\ref{lem:fusion}(2) holds at
every intermediate limit.

\subsection*{Cardinals}
The forcing $\PP$ has the $\kappa$-chain condition. Given
$\langle p_\eta:\eta<\kappa\rangle$, press down a bound for
$\supp(p_\eta)\cap\eta$ on the stationary set of $\eta$ of cofinality
$\omega_1$. After fixing this bound, thin to a stationary set on which
the restrictions below the bound agree, since each bounded initial
iteration has size less than $\kappa$. Choose two indices in increasing
order with the first support below the second index. The supports beyond
the common part are disjoint, so the conditions are compatible.

Lemma~\ref{lem:fusion}(3) preserves $\omega_1$, and the chain condition
preserves $\kappa$. The collapses make every $\gamma<\kappa$ have size
at most $\aleph_1$. There are $\kappa$ distinct Sacks reals. Conversely,
$|\PP|=\kappa$ and $\kappa^{<\kappa}=\kappa$ in the ground model, so
counting nice names gives $\cc=\kappa=\aleph_2$.

\begin{lemma}[Ground-model clopen tests]\label{lem:tests}
Let $\delta\le\kappa$. In a $\PP_\delta$-extension, for every perfect
tree $T$ there is a sequence $V=(V_k:k<\omega)$ of clopen sets whose
sequence of codes belongs to the ground model, such that for each
$a\in 2^\omega$ the set
\[
  \{z\in[T]:\ \ind_{V_k}(z)=a(k)\text{ for all }k<\omega\}
\]
contains the body of a perfect subtree of $T$. Clopen sets are always
interpreted from their finite codes.
\end{lemma}

\begin{proof}
Start below any condition forcing $\dot T$ to be perfect. By fusion
construct ground-model clopen sets $W_l$ so that every binary outcome
of the first $l$ tests is forced to occur on $[\dot T]$. Let $N$ be the
size of the current front. Each old outcome cuts out a nonempty
relatively clopen, hence perfect, part of $[\dot T]$. Under each
assignment in turn, find for every old outcome $2N$ disjoint basic cones
contained in that outcome and meeting $[\dot T]$. Incorporate the
extensions by Lemma~\ref{lem:fusion}(1). Take $L$ at least as large as
all the string lengths used. Strengthen again in turn to specify inside
each chosen cone a subcone of length $L$ still meeting $[\dot T]$.

For a fixed old outcome, select two strings from each assignment's list
so that all $2N$ selections are distinct. This can be done successively
since each list has size $2N$. Cones for different old outcomes are
already disjoint. Let $W_l$ be the union, over all outcomes and
assignments, of the second cone in each selected pair. It excludes every
first cone. Thus each old outcome admits both extensions.

At the fusion bound, compactness makes the map given by all the tests
onto $2^\omega$. Put $V_k=W_{2k}$. Each fiber for the even tests is
compact and maps onto $2^\omega$ by the odd tests. It is uncountable
and therefore contains a perfect subset.
\end{proof}

\section{Two ultrapowers and coherent Boolean homomorphisms}\label{sec:bool}

Let $\VV$ be the ground model and fix a normal measure $\UU$ on $\kappa$.
Take the transitive collapses of the ultrapower by $\UU$ and then of
the ultrapower formed in $M$ by $j(\UU)$, writing
\[
  j:\VV\longrightarrow M,\qquad k:M\longrightarrow N.
\]
Put
\[
  \kappa_1=j(\kappa),\qquad \kappa_2=k(\kappa_1),\qquad
  P^1=j(\PP),\qquad P^2=k(P^1).
\]

For $s\in M$ we need to distinguish two images. The expression $j(s)$
uses the external embedding of $\VV$, applied to $s$ as a set.
The definition of the first ultrapower class from its measure is
carried by $j$ to the definition of the second class inside $M$. Hence
$j(s)\in N$ and $j(j(a))=k(j(a))$ for each $a\in\VV$. In particular
$j(P^1)=P^2$.

The initial segment of $P^1$ at $\kappa$ is $\PP$, and that of $P^2$
at $\kappa_1$ is $P^1$. Indeed, each shorter initial iteration below
$\kappa$ belongs to $H_\kappa$ and is fixed by $j$. Countable supports
are bounded in $\kappa$, so the iteration at the cut is the union of
these initial segments. The same argument applies to the second cut.
Thus $k(r)=r$ for $r\in P^1$, and we can use $r$ directly in the first
$\kappa_1$ stages of $P^2$. On the other hand, for $s\in P^1$ we have
\[
  j(s)\res\kappa_1=j(s\res\kappa)=s\res\kappa.
\]
All coordinates of $j(s)$ beyond the common initial segment are at or
above $\kappa_1$.

For $\kappa\le\xi\le\kappa_1$ let $P^1_\xi$ be the corresponding
initial iteration in $M$. In $\VV$ define
\[
 \DD_\xi=\{(r,s)\in P^1\times P^1_\xi:r\res\kappa=s\res\kappa\},
 \qquad \widehat{(r,s)}=r\cup j(s)\in P^2_{j(\xi)}.
\]
Order $\DD_\xi$ coordinatewise. The union uses the common initial
segment only once. Since $r$ extends $j(s)\res\kappa_1$, the remaining
names of $j(s)$ can be appended to $r$. The map is order preserving and
commutes with restriction from $\xi$ to $\zeta$. Cutting the second
component at $\zeta$ before taking the union gives the restriction of
the union to $j(\zeta)$.

Take both regular open completions in $\VV$,
\[
  \AAa_\xi=\RO(\DD_\xi),\qquad \BB_\xi=\RO(P^2_{j(\xi)}).
\]
Identify earlier algebras with complete subalgebras. Restriction is a
forcing projection since every strengthening of the initial segment
can be followed by the original tail. On the $\DD_\xi$ side restriction
keeps the first component and shortens the second. Write $\proj_\zeta(b)$
for the least element of the earlier algebra above $b$, indexing the
two systems by the same cuts as above. On conditions this is just
restriction. We use the same symbol for a condition and its Boolean
value. For $a$ in the earlier algebra,
\[
 a\wedge b\ne 0\quad\Longleftrightarrow\quad
 a\wedge\proj_\zeta(b)\ne 0,
\]
since $a\wedge b=0$ is equivalent to $b\le\neg a$ and the earlier
algebra contains $\neg a$.

\begin{lemma}[Coherence at initial segments]\label{lem:hom}
There are Boolean homomorphisms $\pi_\xi:\BB_\xi\to\AAa_\xi$, each
extending all preceding ones, such that $\pi_\kappa$ is the identity
under the identifications with $\RO(P^1)$, and
\begin{equation}\label{eq:hat}
  d\le\pi_\xi(\widehat d)\qquad (d\in\DD_\xi).
\end{equation}
Only preservation of finite Boolean operations is required.
\end{lemma}

\begin{proof}
Start with the identity. At a new cut $\xi>\kappa$ temporarily force
with $\AAa_\xi$ and let $L$ be the generic ultrafilter. We seek an
ultrafilter on the ground-model algebra $\BB_\xi$ containing
\[
 \bigcup_{\kappa\le\zeta<\xi}\{b\in\BB_\zeta:\pi_\zeta(b)\in L\}
 \ \cup\ \{\widehat d:d\in\DD_\xi,\ d\in L\}.
\]

To check finite intersections, combine the finitely many terms of the
first kind at their largest cut $\zeta$ into $b$ with $\pi_\zeta(b)\in L$.
If there are none, use $\zeta=\kappa$ and $b=1$. Take a common extension
$d\in\DD_\xi\cap L$ of the finitely many conditions of the second kind.
Its restriction $d_0$ to $\zeta$ belongs to $L$. The earlier homomorphism
and \eqref{eq:hat} give $b\wedge\widehat d_0\ne 0$. Since $\widehat d_0$
is the projection of $\widehat d$, we get $b\wedge\widehat d\ne 0$.
The argument applies at limit cuts as well.

Choose a name for such an ultrafilter. Map each element to the Boolean
value of its membership in that name. This gives \eqref{eq:hat}, and
taking complements gives equality with the earlier maps on their
domains. The entire recursion takes place in $\VV$.
\end{proof}

\subsection*{Preserving a finite front}
Omit the top subscript $\kappa_1$ from $\DD,\AAa,\BB,\pi$. Let
$F=\{\gamma_0<\cdots<\gamma_{h-1}\}\subseteq[\kappa,\kappa_1)$ be a
finite set of Sacks coordinates. The notation $s[\sigma]$ restricts
just these coordinates. We identify the front on $F$ with the front
on $j(F)$ by using the same finite strings in the same order.

\begin{lemma}[Simultaneous extension]\label{lem:simul}
Suppose $(r,s)\in\DD$, $m<\omega$, $W\subseteq\Fr(F,m)$, and
$b\in\BB$ is a Boolean value for the second iteration computed in $N$.
Assume that
\begin{equation}\label{eq:pre}
  (r,s[\sigma])\le\pi(b)\qquad(\sigma\in W).
\end{equation}
Then in $N$ the condition $r$ forces in $P^1$ that the tail of $j(s)$
in $P^2$ has a strengthening $t$ preserving the first $m$ splitting
levels on $j(F)$ such that $t[\sigma]$ forces $b$ for every $\sigma\in W$.
\end{lemma}

\begin{proof}
Regard an assignment as a finite sequence in coordinate order. For a
full assignment $u$ set
\[
 B_u=\widehat{(r,s[u])}\wedge
 \begin{cases}b,&u\in W,\\1,&u\notin W.\end{cases}
\]
Thus $\pi(B_u)\ge(r,s[u])$. For an assignment $u$ to the first $l<h$
coordinates define, by backward recursion,
\begin{equation}\label{eq:proj}
 B_u=\bigwedge_{w\in 2^m}\proj_{\gamma_l}(B_{u\cat w})
       \quad\text{in }\BB_{\gamma_l}.
\end{equation}
Here $u\cat w$ appends the whole string $w$ as one entry.

Put $\gamma_h=\kappa_1$ and, for $u$ of length $l\le h$, set
$d_u=(r,(s\res\gamma_l)[u])$. We claim
\[
  B_u\le\widehat{d_u},\qquad \pi_{\gamma_l}(B_u)\ge d_u .
\]
Both statements hold at the leaves. Distinguish the two projections by
superscripts. The first inequality follows by monotonicity from
$\proj^{\BB}_{\gamma_l}(\widehat{d_{u\cat w}})=\widehat{d_u}$. For the
second, coherence and minimality of the projection give
\[
 \pi_{\gamma_l}\bigl(\proj^{\BB}_{\gamma_l}B_{u\cat w}\bigr)
 \ \ge\ \proj^{\AAa}_{\gamma_l}\bigl(\pi_{\gamma_{l+1}}(B_{u\cat w})\bigr)
 \ \ge\ \proj^{\AAa}_{\gamma_l}d_{u\cat w}=d_u.
\]
Indeed, the left side belongs to the earlier algebra and bounds the
image of the unprojected element from above. Take the finite meet over
$w$ to finish the induction. Projecting $B_\varnothing$ to $\BB_\kappa$
now gives a value at least $r$, since $\pi_\kappa$ is the identity.
When $F$ is empty only this last projection is needed.

We explain the forcing content of \eqref{eq:proj}. For a later Boolean
value $B'$, its projection forces that $B'$ is nonzero in the quotient.
Every nonzero earlier value below the projection is compatible with $B'$.
Consequently $B_u$ forces that, over \emph{one and the same} earlier
generic, every $w$ admits a continuation into $B_{u\cat w}$. By the
first inequality above, we may take each continuation inside the
prescribed cone.

At the last split, strengthen in each cone to realize the required
Boolean value. In choosing a tail condition below a nonzero quotient
value, we can also require it to extend the indicated actual condition,
since such extensions are dense below that value. At an earlier split,
first strengthen up to the next protected coordinate to enter $B_{u\cat w}$.
Then append the strengthening given by induction for all later
requirements. The continuations for different $w$ start in different
cones of one tree. Take the union of their subtrees and use the later
names according to the cone entered. This preserves the first $m$
splitting levels simultaneously. The maximum principle gives names for
the choices. Projecting back to $\BB_\kappa$ yields the assertion over
the first iteration.

There is a support issue in reassembling two successive pieces of a
countable support iteration. The support of the later condition may at
first be given only by a name. Between adjacent protected positions,
once $w$ has been chosen, we may strengthen freely. Apply
Lemma~\ref{lem:fusion}(3) in that interval to cover the later support by a
countable list. Translate the names along that list, using the trivial
condition at unused coordinates. The union of the lists for finitely
many $w$ is countable. The same strengthening is available before the
first protected position.

Finally, $\widehat{(r,s[u])}$ and $b$ have regular open representatives
in $N$. Finite meets and initial projections here are absolute. For
example, to project an open set, take the downward closure of its
restrictions and then the regular open hull. This computation quantifies
over the same partial orders in the two universes. Thus the $B_u$ and
the final comparison with $r$ are valid in $N$. The external
homomorphisms served only to establish the comparison. The amalgamations
can all be performed in $N$.
\end{proof}

The order in \eqref{eq:proj} matters. Separate extensions for full
assignments may impose incompatible requirements at earlier coordinates.
Projecting each possibility to the cut before the split and then taking
the meet produces a common earlier choice that admits every required
continuation.

\section{Transfer to the original vertices}\label{sec:transfer}

Fix a $\PP$-name $\dot c$ forced to be a coloring of $[\kappa]^2$ into
a positive integer $d$. If originally given below just one condition,
complete it arbitrarily to a coloring elsewhere. Put
\[
 \dot c_1=j(\dot c),\qquad \dot c_2=j(\dot c_1),\qquad
 b_e=\bv{\dot c_2(\kappa,\kappa_1)=e}_{P^2},\qquad a_e=\pi(b_e)
 \quad(e\in d).
\]
The $a_e$ form a finite Boolean partition of unity, possibly with zero
terms.

Let $G$ be $\PP$-generic over $\VV$. In $\VV[G]$, write $\QQ$ for the
tail of $P^1$ after $G$ as defined in $M[G]$. Factoring $\DD$ over
the common initial segment gives a forcing equivalent to $\QQ\times\QQ$.
Write $\bar a_e$ for the induced partition in its completion. We record
three facts about the models involved.

\begin{enumerate}
\item \emph{Closure.} The normal ultrapower satisfies
$M^\kappa\cap\VV\subseteq M$. If $f_i$ represents the $i$th term, recover
the sequence in $M$ by evaluating
$j(\langle f_i:i<\kappa\rangle)(i)(\kappa)$ for $i<\kappa$. In
particular all subsets of $\PP$ belong to $M$.

In $\VV[G]$, the model $M[G]$ is closed under countable sequences of
its elements. Choose names in $M$ for the terms and bound the ranks of
these ground-model names by an ordinal. Below a condition of $G$ if
necessary, use antichains in $\VV$ of size at most $\kappa$ to decide
the names chosen at each position. The table of antichains and names
belongs to $M$. Evaluating at $G$ recovers the sequence. In particular
the two extensions have the same reals and codes for countable
ordinals, and countable sequences of $\QQ$-conditions chosen externally
are available for fusion internally.

\item \emph{Lifting conditions.} A tail condition $q$ in $M[G]$ can be
lifted to $s\in P^1$ with $s\res\kappa\in G$ whose tail after evaluation
at $G$ is $q$, up to equivalent names. Apply Lemma~\ref{lem:fusion}(3)
in $M$ to the support name. After strengthening in $G$, cover the
support by a ground-model countable set. Insert trivial conditions on
unused coordinates and translate the two-step names coordinate by
coordinate. Finitely many lifts can be given a common stronger initial
segment. Write $s/G$ for the resulting tail. Restriction to an initial
segment and restriction by finite addresses commute with evaluation
at $G$.

\item \emph{Intersections.} In $\VV[G]$, an intersection of at most
$\aleph_1$ members of $\UU$ contains a ground-model member of $\UU$.
Use the $\kappa$-chain condition to decide the terms of an enumeration.
All possible values together form a ground-model family of size less
than $\kappa$, so apply $\kappa$-completeness there. We make no
assumption that $\UU$ measures new subsets.
\end{enumerate}

\subsection*{Comparison in the quotient}
The lifting argument shows that the map in $\VV[G]$
\[
 \DD/G\longrightarrow\QQ\times\QQ,\qquad (r,s)\longmapsto(r/G,s/G)
\]
is order preserving with dense range. If two images are compatible,
choose common extensions in each factor in $M[G]$. Lift both extensions
and strengthen to a common initial segment in $G$ forcing all the
required comparisons. This gives a common extension in $\DD/G$. The
comparisons arise from the factorization in $M$ and concern the same
conditions in $\VV$. Hence the completions are isomorphic. Write
$\bar a$ for the quotient image of $a\in\AAa$. In particular, if
$d_0=(r,s)$ has common initial segment $g$, then
\begin{equation}\label{eq:quot}
 g\Vdash_{\PP}(r/\dot G,s/\dot G)\le\bar a
       \quad\Longrightarrow\quad d_0\le a .
\end{equation}
Otherwise extend $d_0$ below $\neg a$. Its common initial segment forces
this extension to be nonzero in the quotient, a contradiction. Passing
to the quotient preserves finite Boolean operations.

Let $\theta$ be a nonzero countable ordinal and put $Z=(2^\omega)^\theta$.
Labels lie in $Z\cup\{\bot\}$, where $\bot$ is a separate symbol. Basic
cylinders specify finite binary strings at finitely many coordinates.
Their codes are fixed by the embeddings. We always use a tree code to
test whether a new real belongs to a closed set.

\begin{lemma}[Transfer of finite constraints]\label{lem:transfer}
Let $\dot X$ be a ground-model $\PP$-name assigning a label to every
vertex below $\kappa$. Write
\[
 X_i=\dot X^G(i),\qquad \dot x=j(\dot X)(\kappa)/G .
\]
In $\VV[G]$ fix a basic cylinder $C\subseteq Z$, a condition $q\in\QQ$,
a finite set of tail Sacks coordinates $F$, a number $m<\omega$,
$W\subseteq\Fr(F,m)$, and $D\subseteq d$. Suppose that in the product
\begin{equation}\label{eq:product}
  \bigl(\bv{\dot x\in C},q[\sigma]\bigr)
           \le\bigvee_{e\in D}\bar a_e\qquad(\sigma\in W),
\end{equation}
where the first component is a Boolean condition in the first factor.
Then there is $L\in\UU$ such that for each $i\in L$ with $X_i\in C$
there is a single $q'\le_{F,m}q$ satisfying
\[
 q'[\sigma]\Vdash_{\QQ}\dot c_1(i,\kappa)\in D
       \qquad(\sigma\in W).
\]
\end{lemma}

Here and below, the initial generic $G$ has been substituted in tail
names. The tail forcing relation for actual colors is computed in $M[G]$.

\begin{proof}
Lift $q$ to $s\in P^1$ and strengthen its initial segment to $g\in G$
forcing \eqref{eq:product} for this lift. The finite coordinate set,
assignments and cylinder code are ground-model objects. Write
$b=\bigvee_{e\in D}b_e$.

Let $\Psi(i)$ denote the following assertion about the tail with
parameters $s,\dot c_1,\kappa,F,m,W,D$,
\[
  \exists t\le_{F,m}s/\dot G\quad
  \forall\sigma\in W\quad
       t[\sigma]\Vdash_{\QQ}\dot c_1(i,\kappa)\in D.
\]
Define $\bad$ in $\VV$ to consist of the $i<\kappa$ for which some
$t_i\le g$ satisfies both of the following tests.
\begin{itemize}
\item[(a)] In $\VV$, $t_i\Vdash_{\PP}\dot X(i)\in C$.
\item[(b)] In $M$, $t_i\Vdash_{\PP}\neg\Psi(i)$.
\end{itemize}
The second test uses a fixed forcing formula relativized to $M$. In
the first we can use an equivalent small name for the individual
label. Both initial Boolean values are available in $\VV$ and give the
same truth tests at the actual $G$.

Suppose $\bad\in\UU$. Choose the $t_i$ on this set and complete the
sequence arbitrarily elsewhere. By \L o\'s's theorem and normality,
\[
 r=[i\mapsto t_i]_{\UU}=j(\langle t_i:i<\kappa\rangle)(\kappa)
\]
is a $P^1$-condition below $g$ forcing $j(\dot X)(\kappa)\in C$ in $M$.
Replace the common initial segment of $s$ by $r\res\kappa$, obtaining
$s'$. This new initial segment extends $g$. Its choice and
\eqref{eq:quot} give
\[
  (r,s'[\sigma])\le\pi(b)\qquad(\sigma\in W).
\]
Indeed, in every initial generic containing $r\res\kappa$, the tail of
$r$ forces the label test by the factorization of the assertion in $M$.
The test reads only finitely many bits, so the same regular open set
computes its Boolean value externally. The second component is the
specified restriction of the lift. Apply \eqref{eq:product}, using
$\pi(b)=\bigvee_{e\in D}a_e$. By Lemma~\ref{lem:simul}, in $N$ the
condition $r$ forces the existence of the required simultaneous
strengthening.

Now apply $j$ to test (b) for the selected witnesses and evaluate at
$\kappa\in j(\bad)$. The parameters in this application change as follows.
\[
\begin{array}{@{}ll@{}}
\toprule
\text{Internal test described in }\VV&
\text{Image test described in }M\\
\midrule
 M & N\\
 \PP,\ \text{initial condition }t_i & P^1,\ \text{initial condition }r\\
 P^1,\ \text{lift }s & P^2,\ \text{lift }j(s)\\
 (F,m),\ W & (j(F),m),\ \text{ordered copy of }W\\
 \dot c_1(i,\kappa) & \dot c_2(\kappa,\kappa_1)\\
\bottomrule
\end{array}
\]
Here we use the definition of $M$ from $\UU$. Under $j$ the fixed
formula relativized to $M$ becomes the corresponding formula relativized
to $N$. It says that $r$ forces that no such simultaneous strengthening
exists. Strengthening the initial segment of $j(s)$ to that of $j(s')$
does not change its tail below $r$. This is a contradiction.

Take $L=\kappa\setminus\bad$. If at the actual $G$ we had $i\in L$
with $X_i\in C$ and no required strengthening, the two truth lemmas for
the initial forcing would yield a common strengthening in $G$ witnessing
$i\in\bad$.
\end{proof}

\subsection*{Checking the indices with representatives}
Represent $s,F$ by $[j_0\mapsto s_{j_0}]_{\UU}$ and
$[j_0\mapsto F_{j_0}]_{\UU}$. In the double ultrapower the outer measure
quantifier is over $i$, the inner one over $j_0$,
\[
 (\UU i)(\UU j_0)\,\varphi(i,j_0)
 \quad\Longleftrightarrow\quad
 \{i:\{j_0:\varphi(i,j_0)\}\in\UU\}\in\UU .
\]
Two applications of \L o\'s's theorem represent $\kappa,\kappa_1$ by
$i,j_0$, respectively. The condition $k(r)=r$ is represented by $t_i$,
whereas $j(s),j(F)$ are represented by $s_{j_0},F_{j_0}$. For fixed $i$
we have $t_i\in\PP_{j_0}$ for measure-one many $j_0$, since its support
is bounded. Thus test (b) says pointwise that $t_i$ forces the tail
starting at $j_0$ to admit no simultaneous realization of
$\dot c(i,j_0)\in D$ on the designated front while preserving the
specified splitting levels. Lemma~\ref{lem:simul} gives the opposite
assertion with exactly the same order of measure quantifiers.

\section{Reading the product partition continuously}\label{sec:reading}

For a countable product $Z=(2^\omega)^\theta$, call a continuous
injection $J:Z\to Z$ an \emph{iterated perfect embedding} if for every
$\zeta\le\theta$,
\[
 x\res\zeta=y\res\zeta\quad\Longleftrightarrow\quad
 J(x)\res\zeta=J(y)\res\zeta.
\]
Call its image an \emph{iterated perfect set}. The output at $\zeta$
depends only on inputs through $\zeta$. With earlier inputs fixed,
there are still perfectly many choices for this coordinate.

\begin{lemma}[Reading on the product]\label{lem:read}
In $\VV[G]$ there are a condition $p\in\QQ$, a nonzero countable ordinal
$\theta$, a tail name $\dot x$ with values in $Z=(2^\omega)^\theta$
below $p$, and a continuous map
\[
 f:\{(x,y)\in Z^2:x(0)\ne y(0)\}\longrightarrow d
\]
with the following properties.
\begin{enumerate}
\item Each pair in the domain has a basic rectangular neighborhood
$C\times E$ on which $f$ is constant with value $e$ and
\[
   \bigl(\bv{\dot x\in C},\bv{\dot x\in E}\bigr)\le\bar a_e .
\]
\item For every iterated perfect subset of $Z$, some extension of $p$
forces $\dot x$ to belong to it.
\item Give $\dot x$ the value $\bot$ off $p$. We can choose a
ground-model labeling name $\dot X$ as in Lemma~\ref{lem:transfer}
so that $\dot x=j(\dot X)(\kappa)/G$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fuse in $\QQ$. Always include the first tail coordinate $\kappa$ in
the finite protected set. Gradually include all Sacks coordinates used
so far, with the number of protected levels tending to infinity. At each
step consider all ordered pairs of assignments on the current front
whose strings at $\kappa$ differ. For each pair in turn, strengthen
the product of the two restrictions to decide the finite partition
$(\bar a_e:e\in d)$. The assignments are separated at the first
coordinate, so Lemma~\ref{lem:fusion}(1) amalgamates both extensions into
\emph{one} condition preserving the specified splittings. Further pairs
can be treated without disturbing these decisions.

Let $p$ be the fusion bound. Enumerate in ordinal order the Sacks
coordinates used, including $\kappa$, and let $\theta$ be their order
type. Below $p$ let $\dot x$ list the splitting addresses of the generic
branches in the corresponding trees of $p$. Each tree is evaluated
using the preceding generic. Prescribing finitely many address prefixes
for $\dot x$ amounts exactly to restricting the corresponding trees of
$p$. Two points with different first addresses separate at some finite
step, which supplies a rectangle and a color. The relevant splittings
are preserved thereafter. In particular, if two decision rectangles
overlap, the common refinement of their finite address restrictions
gives a nonzero product condition below $(p,p)$. Their colors agree.
This proves (1) and continuity on the stated domain.

For (2), fix a code for an iterated perfect embedding. Successively
restrict each tree to the next addresses allowed by its image above the
previous output addresses. The previous output determines a unique
input prefix. For this prefix, varying the next input over $2^\omega$
gives a perfect set of allowed addresses by continuity and injectivity
at that coordinate. Under the address homeomorphism from $2^\omega$
to the body of the current tree, this set is the body of a perfect
subtree. Name the subtree using the preceding generic. Only the
enumerated Sacks coordinates change, so the other names can be
reattached unchanged. At limits, compactness and closedness give
compatible prefixes. This construction uses the dependence of later
trees on earlier generics. The closure established in
Section~\ref{sec:transfer} puts the countable construction, conditions,
and real codes in $M[G]$.

For (3), take in $M$ a $P^1$-name representing this tail name. If needed,
assign a default value outside a condition in $G$. By normality this
name has the form $j(H)(\kappa)$ for a function $H$ in the ground model.
By \L o\'s's theorem, $H(i)$ is a $\PP$-name for a label on a set in
$\UU$. Use $\bot$ at the exceptional indices and combine the names into
$\dot X$. Each individual name can be replaced by an equivalent nice
name of hereditary size less than $\kappa$ without changing the forced
value in the ultrapower.
\end{proof}

\section{A closed family of graphs indexed by reals}\label{sec:graphs}

This section uses only topology and choice. Let $\alpha$ be the order
type of the coordinates after the first, so $\theta=1+\alpha$. Put
$X=2^\omega$ and $Y=X^\alpha$. Thus $Z=X\times Y$. The symbol $X$
denotes the space, while $X_i$ denotes a vertex label.

\begin{lemma}[Finite configurations]\label{lem:configs}
If countably many arbitrary sets cover $Y$, one of them has a nonempty
subset $H$ with the following property. Suppose a nonempty finite list
of points of $H$ agrees through coordinate $\xi<\alpha$, inclusive.
Prescribe a basic neighborhood of each point. There is a new list in
$H$ in the respective neighborhoods, with the same common prefix below
$\xi$ and a different common value at $\xi$. It can be required to
preserve all specified equalities of initial segments between entries
of the original list.
\end{lemma}

\begin{proof}
Treat each member of the cover separately. Fix a prefix $t\in X^\xi$.
A specification consists of finitely many basic neighborhoods and
finitely many requirements that two entries agree on a given initial
segment. For each pair it suffices to specify the longest initial
segment of agreement, so even preservation of all such equalities uses
only finitely many requirements. For fixed $t$ there are countably many
specifications.

For the current set and one specification, consider all $v\in X$ for
which the set contains a list satisfying the specification with common
prefix $t\cat\langle v\rangle$. If there are only countably many such
$v$, delete every point of the current set starting with one of those
prefixes. Perform these deletions simultaneously for all prefixes and
specifications. Iterate until the set stabilizes, taking intersections
at limits. Strict deletion at every step would give more distinct
points than the cardinality of the original set.

For a fixed prefix each specification causes a nonempty deletion at
most once. The set of admissible $v$ can only shrink and becomes empty
after that deletion. Thus for a fixed $t$ the next values directly
forbidden at $t$, over all steps and all members of the cover, form a
countable set. If all members were exhausted, build a point of $Y$
coordinate by coordinate, avoiding at each prefix these countably many
values. The point could never be deleted from any member originally
containing it, a contradiction. Choose a nonempty stabilized set $H$.
Each realizable specification there admits uncountably many common
next values, as required.
\end{proof}

\begin{lemma}[Closed family of graphs]\label{lem:graphs}
For the map $f$ of Lemma~\ref{lem:read} there are $D\subseteq d$ with
$|D|\le 2$, an iterated perfect embedding $J$ with image $K\subseteq Z$,
and a closed relation $R\subseteq X\times K$ with the following properties.
\begin{enumerate}
\item For each $z\in X$ the section $R_z=\{x:(z,x)\in R\}$ is the graph
of a function of the first coordinate. On any two distinct points of
this section both ordered values of $f$ belong to $D$.
\item A fixed rule assigns to every sequence $V=(V_k:k<\omega)$ of
clopen tests an iterated perfect set $K_V\subseteq K$. If $V$ satisfies
the conclusion of Lemma~\ref{lem:tests} on a tree $T$, then for each
$x\in K_V$ the set $\{z\in[T]:x\in R_z\}$ contains a perfect subset.
\item On pairs of points of $K$ with different first coordinates, there
is a relatively clopen test decided by finite information. If it passes,
both colors lie in $D$. If it fails, the two points cannot lie in a
common section.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Choosing a common pair of colors.}
For each $x\in X$, take an ultrafilter $D_x$ on
$\{(s,t)\in X^2:s<_{\mathrm{lex}}t\}$ containing the trace of every
neighborhood of $(x,x)$. These traces have the finite intersection
property. Define
\[
 h(x,y)=\lim_{D_x}\bigl(f((s,y),(t,y)),f((t,y),(s,y))\bigr).
\]
The limit exists because the range is finite. We need no measurability
of $h$.

Fix a Boolean homomorphism $\tau:\mathcal P(X)\to\RO(X)$ fixing all
clopen sets. For existence, as in Lemma~\ref{lem:hom}, force with
nonempty open sets. Extend the filter generated by the ground-model
clopen neighborhoods of the generic point to an ultrafilter on the
ground-model power set algebra. Take the Boolean values of membership
in that ultrafilter.

For each $y$ there are a pair $d^*$ of colors and a nonempty basic
clopen set $U$ such that
\[
 U\le\tau(\{x:h(x,y)=d^*\}).
\]
Apply Lemma~\ref{lem:configs} to the countable cover indexed by
$(d^*,U)$. Fix the resulting $H$ and let $D$ consist of the components
of $d^*$. For any finite list $(y_w)$ in $H$ and any nonempty basic
cone $U'\subseteq U$, preservation of finite meets gives
\[
 \tau\left(U'\cap\bigcap_w\{x:h(x,y_w)=d^*\}\right)\ge U'\ne 0.
\]
There is one $x\in U'$ realizing all the equalities $h(x,y_w)=d^*$.
Using finite intersections in $D_x$, choose $s<_{\mathrm{lex}}t$ in
$U'$ realizing all the ordered color pairs at once. By continuity we
can take disjoint smaller cones about $s$ and $t$ and a neighborhood
of each $y_w$ so that the same ordered color pair persists whenever
the two tail parameters both lie in that neighborhood of $y_w$.
The two parameters may now be different.

\medskip
\noindent\emph{Preserving earlier coordinates.}
First suppose $\alpha>0$. Choose $(\xi_n:n<\omega)$ in which each
$\xi<\alpha$ occurs infinitely often. Given $w\in Y$, at step $n$ read
the next unread bit of $w(\xi_n)$ and denote it by $w[n]$. We construct
\[
 J(u,w)=(s_u,y_{u,w})\qquad(u\in X,\ w\in Y).
\]
At each node of depth $n$ in a binary tree for the first coordinate,
keep a cone in $X$, representatives in $H$ for the $2^n$ possible
histories of tail bits, and a basic neighborhood for each representative.
Start with $U$ and one representative. At a fixed node maintain the
following invariant for every $\zeta\le\alpha$. If two histories agree
on all bits read so far assigned to coordinates below $\zeta$, their
representatives agree below $\zeta$.

First split the cone in two by the common choice of colors for the
whole finite list above. On each side add one tail bit at coordinate
$\xi_n$. Group the histories according to all old bits assigned to
coordinates at most $\xi_n$. The representatives in one group agree
through $\xi_n$. Use Lemma~\ref{lem:configs} to make a second copy of
this list in the prescribed neighborhoods. The old list corresponds
to the new bit $0$ and the new list to $1$. Preserve the specified
initial-segment equalities within the group. Between distinct groups
the equalities still required concern only coordinates below $\xi_n$,
whose values have not changed. Separate the two values at $\xi_n$ for
each group by disjoint clopen sets. Shrink the clopen neighborhoods
and the first-coordinate cones so that they are nested along branches,
retain earlier separations, and have diameters tending uniformly to
zero in compatible product metrics.

Taking limits defines a continuous $J$. The invariant ensures that
each output coordinate depends only on the current and earlier inputs.
Conversely, if the first inputs agree, take the least tail coordinate
where the inputs differ. When the first differing bit there was read,
the outputs at that coordinate were separated by disjoint clopen sets.
Different first inputs are separated by the cone tree itself. Thus
$J$ is an iterated perfect embedding. Each first-coordinate split
precedes the new tail bit of the same step. Consequently, for $u\ne u'$
and $l=\min\{n:u(n)\ne u'(n)\}$,
\begin{equation}\label{eq:history}
 \bigl(\forall n<l\quad w[n]=w'[n]\bigr)
 \quad\Longrightarrow\quad f(J(u,w),J(u',w'))\in D.
\end{equation}
The reverse ordering gives the same conclusion. The limit points of
the representatives need not belong to $H$.

\medskip
\noindent\emph{Coding the tail history by one real.}
Enumerate the clopen sets as $(B_j:j<\omega)$, with repetitions allowed
and $B_0=B_1=\varnothing$. When $u(n)=0$, put $B(u,n)=\varnothing$.
When $u(n)=1$, let $B(u,n)=B_j$ where $j$ is the length of the run of
zeros immediately preceding this $1$. Define
\[
 (z,J(u,w))\in R\quad\Longleftrightarrow\quad
      \forall n<\omega\quad w[n]=\ind_{B(u,n)}(z).
\]
Each test uses finite information, so $R$ is closed. For fixed $u,z$
all bits $w[n]$ are uniquely determined. If $u,u'$ agree on the first
$l$ bits, their first $l$ tests agree as well. In a common section the
antecedent of \eqref{eq:history} therefore holds. Failure is witnessed
by finitely many bits and precludes a common section. Since $J$ is a
homeomorphism from a compact space onto its image, the comparison is
relatively clopen on pairs with different first coordinates.

\medskip
\noindent\emph{An iterated perfect set for each test sequence.}
Given $V$, take the least $j_k$ with $B_{j_k}=V_k$, and put
$\zeta_k=\xi_k$ so that each target coordinate recurs infinitely often.
Build $u$ by concatenating blocks. In block $k$ first pad with a string
of ones, then write $0^{j_k}1$ so that its final $1$ occurs at a position
$n_k$ with $\xi_{n_k}=\zeta_k$. Use the least possible padding length.
Next choose freely between $11$ and $01$. These alternatives have
equal length, yield only empty tests and end in $1$. Thus all positions
$n_k$ are independent of the free choices. The only prescribed tests
that can be nonempty are the $V_k$ at $n_k$.

Leave all $w[n_k]$ free and set every other tail bit to zero. Every
target coordinate has infinitely many free bits, and the first
coordinate has infinitely many binary choices between blocks of equal
length. The resulting inputs form a product of perfect sets, one in
each coordinate. Its image under $J$ is $K_V$. For any such point,
$\ind_{V_k}(z)=w[n_k]$ for every $k$ suffices for membership in $R_z$.
Lemma~\ref{lem:tests} supplies the required perfect subset of $[T]$.

If $\alpha=0$, simply construct the first-coordinate cone tree using
the unique empty tail and put $R_z=K_V=K$ for all $z,V$. The maps,
closed sets, and rules for the tests have countable codes, interpreted
by the same rules in further extensions.
\end{proof}

\section{Choosing the vertices in the extension}\label{sec:recursion}

Work again in $\VV[G]$ and fix the objects from
Lemmas~\ref{lem:read} and~\ref{lem:graphs}. For $x,y\in K$ and $e\in d$,
let $\Phi(x,y,e)$ say that their first coordinates differ and that
$e\in D$ whenever the history comparison in \eqref{eq:history} passes.
For the empty tail the comparison always passes. The relation $\Phi$
is relatively open in $K^2\times d$, since the comparison uses finite
information from the addresses given by $J^{-1}$. In particular,
\begin{equation}\label{eq:phi}
 x,y\in R_z\quad\text{and}\quad\Phi(x,y,e)
       \quad\Longrightarrow\quad e\in D .
\end{equation}

\begin{lemma}[Adding the constraint from one vertex]\label{lem:add}
Suppose $q\le p$ forces $\dot x\in K$. Fix $(F,m)$ specifying the
splittings to preserve. There is $L(q,F,m)\in\UU$ such that for every
$i\in L(q,F,m)$ with $X_i\in K$ some $q_i\le_{F,m}q$ forces
\[
 \Phi(X_i,\dot x,\dot c_1(i,\kappa)).
\]
\end{lemma}

\begin{proof}
First fix any $x\in K$. Shrink the first tree of $q$ while preserving
the specified splitting levels so that the first addresses of all its
branches, measured in the tree of $p$, avoid a neighborhood of $x(0)$.
It suffices to shrink inside the one protected cone that could contain
this address. Compactness then gives a basic neighborhood to avoid.

For each $y\in K$ with $y(0)\ne x(0)$ choose a basic rectangular
neighborhood of $(x,y)$ separating the first coordinates such that one
of the following holds relative to $K$.
\begin{enumerate}
\item The history comparison fails throughout the rectangle.
\item The history comparison passes and the rectangle satisfies
Lemma~\ref{lem:read}(1) with color in $D$.
\end{enumerate}
This uses \eqref{eq:history}. After shrinking the first tree, finitely
many second neighborhoods suffice to cover all possible second labels.
Indeed, the part of $K$ remaining after excluding a basic neighborhood of
$x(0)$ in the first coordinate is compact. This finite cover persists
under interpretation of the codes, so it also covers new addresses in
later extensions.

Use Lemma~\ref{lem:fusion}(1) to decide successively under each
assignment a second neighborhood containing the second label. This gives
$t\le_{F,m}q$. Inside the intersection of the finitely many corresponding
first neighborhoods, choose a basic cylinder $C_x$ containing $x$. Let
$W$ consist of the assignments using case (2). Then
\[
 \bigl(\bv{\dot x\in C_x},t[\sigma]\bigr)
       \le\bigvee_{e\in D}\bar a_e\qquad(\sigma\in W).
\]
Apply Lemma~\ref{lem:transfer} once to the entire $W$. For each $i$ in
the resulting measure-one set with $X_i\in C_x\cap K$, one strengthening
puts the actual edge color in $D$ on every assignment in $W$. The other
assignments already force the comparison to fail. Finally cover $K$ by
finitely many $C_x$ and intersect the corresponding measure-one sets.
The required set is thus fixed before $i$ is chosen.
\end{proof}

Let $\mathcal V=(\Clop(2^\omega)^\omega)^{\VV}$ be the ground-model
sequences of clopen tests, identified by their codes. They number fewer
than $\kappa$ in the ground model and hence at most $\aleph_1$ in
$\VV[G]$. Fix an enumeration $\langle V_\eta:\eta<\omega_1\rangle$
in which each sequence occurs unboundedly often.

\begin{lemma}[Reflection to an actual vertex]\label{lem:reflect}
Let $B$ be a countable set of previously chosen indices, $L\in\UU$
and $V_*\in\mathcal V$. Suppose some $q\in\QQ$ forces
\[
 \dot x\in K_{V_*}\quad\text{and}\quad
 \Phi(X_i,\dot x,\dot c_1(i,\kappa))\qquad(i\in B).
\]
Then there is $j_*\in L$ above $\sup B$ such that, for $c=\dot c^G$,
\[
 X_{j_*}\in K_{V_*}\quad\text{and}\quad
 \Phi(X_i,X_{j_*},c(i,j_*))\qquad(i\in B).
\]
\end{lemma}

\begin{proof}
The codes of the closed sets, finite comparison and maps, together with
the relevant countable sequences of parameters, have $\PP$-names of
hereditary size less than $\kappa$. This follows from the $\kappa$-chain
condition, regularity of $\kappa$, and $\PP\subseteq H_\kappa$. Each
earlier individual label likewise has a small name. Using codes for
closed sets allows membership tests for new addresses.

If the conclusion fails, take $g\in G$ forcing its failure. In $M$,
$j(g)=g$ forces the corresponding failure for $j(L),j(\dot X),j(\dot c)$,
with all the small parameter names fixed. After evaluating at $G$, the
tail condition $q$ witnesses the required existence at the index
$\kappa\in j(L)$, which is above $\sup B$. The earlier labels at $i\in B$
are unchanged, and the label at $\kappa$ is precisely $\dot x$. This
contradicts the choice of $g$.
\end{proof}

\begin{proposition}\label{prop:select}
There is a strictly increasing sequence
$\langle i_\eta:\eta<\omega_1\rangle$ satisfying
\begin{align}
 X_{i_\eta}&\in K_{V_\eta}\qquad(\eta<\omega_1),\label{eq:target}\\
 \Phi\bigl(X_{i_\nu},X_{i_\eta},c(i_\nu,i_\eta)\bigr)
   &\quad\text{for all }\nu<\eta<\omega_1.\label{eq:edges}
\end{align}
\end{proposition}

\begin{proof}
For each target ordinal $\lambda<\omega_1$ arrange a separate fusion
$(q^\lambda_\eta)_{\eta\le\lambda}$ of length $\lambda$. By
Lemma~\ref{lem:read}(2) it starts below $p$ with a condition forcing
$\dot x\in K_{V_\lambda}$. Use the schedule from
Section~\ref{sec:fusion} for a fixed injection of $\lambda$ into $\omega$.
Require that at $\eta\le\lambda$, in addition to this membership,
$q^\lambda_\eta$ forces
\[
 \Phi(X_{i_\nu},\dot x,\dot c_1(i_\nu,\kappa))\qquad(\nu<\eta).
\]

At step $\eta$, first take fusion bounds for all constructions still
in progress if $\eta$ is a limit. For each $\lambda>\eta$ apply
Lemma~\ref{lem:add} to $q^\lambda_\eta$ and the protection scheduled for
this step. By fact (3) in Section~\ref{sec:transfer}, find a ground-model
$L\in\UU$ contained in all the resulting sets. Now apply
Lemma~\ref{lem:reflect} to the just completed condition $q^\eta_\eta$,
the earlier indices, $V_\eta$ and $L$ to choose $i_\eta$. This gives
\eqref{eq:target} and \eqref{eq:edges}.

Since $i_\eta\in L$, each construction for $\lambda>\eta$ can use
Lemma~\ref{lem:add} to take a successor extension preserving the
designated splittings and adding the new vertex constraint. For each
target, fusion at every intermediate limit has countable length. We
never fuse a single descending sequence of length $\omega_1$.
\end{proof}

\section{The last tree comes from the original iteration}\label{sec:tree}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:meas}]
Write $x_\eta=X_{i_\eta}$. There is a $\delta<\kappa$ such that the
intermediate model $\VV[G\res\delta]$ already contains the following data.
\begin{itemize}
\item The sequences of selected indices and labels and the enumeration
of tests in \eqref{eq:target}.
\item Codes for $J,K,R$, the coordinate schedule $(\xi_n)$, the clopen
enumeration, and the finite comparison rule, together with the table of
actual colors on pairs of selected indices. Omit the schedule if the
tail is empty.
\end{itemize}
These data can be coded by $\aleph_1$ ordinals below $\kappa$. For each
position take a maximal antichain deciding its value. By the
$\kappa$-chain condition, regularity and countable support, the union
of the supports used by all these antichains is bounded in $\kappa$.
Take $\delta$ above that bound. We only need the restricted color table
at this stage. In the intermediate model each ground-model test sequence
still occurs unboundedly often, and the coded assertions
\eqref{eq:target} and \eqref{eq:edges} still hold.

Let $z$ be the Sacks real at stage $\delta$. We claim that
\[
 I_z=\{\eta<\omega_1:x_\eta\in R_z\}
\]
is unbounded in $\omega_1$. Fix $\nu<\omega_1$ and any perfect condition
$T$ in the intermediate model. Working there, apply
Lemma~\ref{lem:tests} to obtain a ground-model test sequence $V_*$.
Choose $\eta>\nu$ with $V_\eta=V_*$. By \eqref{eq:target} and
Lemma~\ref{lem:graphs}(2), $T$ has a perfect subtree forcing
$x_\eta\in R_z$. In fact the prescribed bits of the label determine
the required outcomes of the clopen tests. Only the given codes for
tests, graphs and labels are used, so the subtree is available in the
intermediate model. This gives density for every $\nu$. Each dense
set is defined from data in that model, so one generic real $z$ meets
all these requirements.

The remainder of the iteration preserves $\omega_1$. By
\eqref{eq:edges} and \eqref{eq:phi}, the set
\[
 A=\{i_\eta:\eta\in I_z\}
\]
has size $\aleph_1$ in the final model and $c[[A]^2]\subseteq D$ with
$|D|\le 2$. The original $\PP$-name $\dot c$ was arbitrary. If a
condition forced the existence of a counterexample, choose a name for it
below that condition, complete the name arbitrarily elsewhere, and take
$G$ containing the condition. The construction still produces $A$, a
contradiction. This proves the theorem and hence \eqref{eq:cons}.
\end{proof}

\section{Weakening the large cardinal hypothesis}\label{sec:weak}

We now give a version using only ultrapowers of set-sized models.
The preceding proof from a measurable cardinal can be read independently.

\begin{theorem}\label{thm:ramsey}
If $\kappa$ is strongly Ramsey in the sense of Gitman, the same iteration
as in Theorem~\ref{thm:meas} gives all its conclusions. More generally,
the following hypothesis suffices.

Let $\kappa$ be strongly inaccessible. For every $a\in H_{\kappa^+}$
suppose there are a transitive model $M_0$ of size $\kappa$ and an
external $M_0$-ultrafilter $\UU$ on $\kappa$ with these properties.
\begin{enumerate}
\item $M_0$ satisfies $\ZFC$ without Power Set, with the Collection
scheme and the well-ordering principle. It contains $a,\kappa,V_\kappa$
as elements and is closed under external countable sequences.
\item $\UU$ measures every subset of $\kappa$ in $M_0$, is nonprincipal,
and is normal and $\kappa$-complete for sequences in $M_0$.
\item If $\langle A_\xi:\xi<\kappa\rangle\in M_0$ is a sequence of
subsets of $\kappa$, then $\{\xi:A_\xi\in\UU\}\in M_0$.
This is weak amenability.
\end{enumerate}
\end{theorem}

Gitman's characterization \cite[Definition 1.4 and Proposition 2.8(4)]{Git}
gives the stronger closure $M_0^{<\kappa}\subseteq M_0$ for strongly
Ramsey cardinals. A finite tuple of $H_{\kappa^+}$ parameters can be
coded by a subset of $\kappa$ and recovered by collapsing a well-founded
extensional relation. An $\omega_1$-Ramsey cardinal in the sense of Holy
and Schlicht also satisfies the stated hypothesis
\cite[Definition 5.1, Lemma 2.12 and Theorem 5.5]{HS}. In that formulation,
first take an elementary submodel containing the parameters and then
its transitive collapse. We use only the stated assumptions below.

\begin{proof}
For each given coloring name, first take an equivalent name using a
maximal antichain deciding the color of each edge. Choose $M_0$ with
parameters including this name, the iteration and a bijection from
$\kappa$ onto $\PP$. They all belong to $H_{\kappa^+}$. Since
$V_\kappa\in M_0$, computations of bounded initial iterations and
their names agree with the external ones. The length $\kappa$ order
is the union of these initial iterations. Maximality of the antichains
in the name is tested over the same partial order.

\medskip
\noindent\emph{The two ultrapowers.}
Let $M_1,M_2$ be the ultrapowers of $M_0$ by $\UU,\UU^2$, respectively,
using only functions in $M_0$. For $E\in M_0$ with $E\subseteq\kappa^2$,
put
\[
 E\in\UU^2\quad\Longleftrightarrow\quad
 \{i:\{j_0:(i,j_0)\in E\}\in\UU\}\in\UU .
\]
Clause (3) makes the definition legitimate. By (1) and (2) the two
ultrafilters are countably complete for external countable sequences.
For the product, intersect the outer measure-one sets first and then
intersect the inner sets at a chosen outer index. Thus the ultrapowers
are well founded. We use their transitive collapses. Write
$j:M_0\to M_1$ for the first ultrapower embedding. There are two
elementary maps $k,\sigma:M_1\to M_2$ given by
\[
  k([f])=[(i,j_0)\mapsto f(i)],\qquad
  \sigma([f])=[(i,j_0)\mapsto f(j_0)] .
\]
They satisfy $k\circ j=\sigma\circ j$. This follows from \L o\'s's
theorem, with witnesses selected over sets in the model.

Again put $\kappa_1=j(\kappa)$. Normality gives
$[\mathrm{id}]_{\UU}=\kappa$. In $M_2$ the second index
$[(i,j_0)\mapsto j_0]$ is exactly $\kappa_1$. Indeed, it exceeds
$k(\beta)$ for every $\beta<\kappa_1$, as is seen by taking a
representative of $\beta$ with values below $\kappa$. Conversely, if
$h(i,j_0)<j_0$ almost everywhere, normality makes the row constant
almost everywhere, with value $g(i)$, for almost all $i$. Apply (3)
to the table of tests
$\{j_0:h(i,j_0)=\xi\}\in\UU$, indexed by $(i,\xi)$, to obtain
$g\in M_0$, giving it value zero at exceptional indices. Thus
$[h]=k([g])$ with $[g]<\kappa_1$. The entire initial segment below
the second index is therefore the order-isomorphic pointwise image of
$\kappa_1$ under $k$. The index equals $\kappa_1$, and $k$ fixes each
ordinal below $\kappa_1$.

It follows that $\sigma(\kappa)=\kappa_1$ and that $k$ fixes the objects
of hereditary size less than $\kappa_1$ in $M_1$. Put
$P^1=j(\PP)$ and $P^2=k(P^1)=\sigma(P^1)$. Replace $M,N$ by
$M_1,M_2$ and the external $j(s)$ of Section~\ref{sec:bool} by
$\sigma(s)$. We still have
$\sigma(s)\res\kappa_1=s\res\kappa$, since $s\res\kappa$ is a ground
condition fixed by $j$ and $k$. Both lemmas of Section~\ref{sec:bool}
apply unchanged.

Form the full regular open algebras externally. Internally we need only
sets of conditions defined by fixed forcing formulas, finite operations
and initial projections, all available by Separation. Trees, supports
and names for the shorter internal iterations can be treated in the
corresponding inaccessible rank segments. For the forcing maximum
principle, take a maximal antichain of conditions deciding witnesses,
use Collection to obtain a sufficient set of names, then apply choice
and mix the names.

\medskip
\noindent\emph{The failure tests in the transfer lemma.}
The models $M_0$ and $M_1$ have the same subsets of $\kappa$. In one
direction use $A=j(A)\cap\kappa$. In the other, if $[f]$ is a subset
of $\kappa$, use (3) for the tests $\{i:\xi\in f(i)\}\in\UU$ indexed by
$\xi<\kappa$. In particular, a common coding transfers subsets of
$\kappa\times\PP$ between the models. The coding bijection for $\PP$
is recovered by restricting its $j$-image to $\kappa$.

In Lemma~\ref{lem:transfer}, define in $M_1$ the entire table
$T\subseteq\kappa\times\PP$ of pairs satisfying tests (a) and (b),
using a variable $t$ in place of $t_i$. Test (a) reads only finitely
many bits of an earlier label. Use individual names of hereditary size
less than $\kappa$. Their table is recovered by restricting its
$j$-image to $\kappa$. Thus $T\in M_1$, whence $T\in M_0$. Its projection
$\bad$ belongs to $M_0$. If $\bad\in\UU$, choose a witness sequence
$\vec t$ in $M_0$. Set $r=j(\vec t)(\kappa)$. Test (a) gives the same
product inequality as before.

For test (b), apply $\sigma$ to the universal assertion in $M_1$ over
$\bad$. Here $\kappa\in\sigma(\bad)$ and $\sigma(\vec t)(\kappa)=r$.
Indeed,
\[
 \vec t=j(\vec t)\res\kappa,\qquad
 \sigma(\vec t)=k(j(\vec t))\res\kappa_1,\qquad
 k(j(\vec t))(\kappa)=k(r)=r .
\]
Use the same calculation for $\bad$. Once again, $M_2$ gives opposite
forcing assertions below the very same $r$. This proves
Lemma~\ref{lem:transfer} and retains the explicit definition
$L=\kappa\setminus\bad$ of its output.

\medskip
\noindent\emph{Closure in the generic extension.}
Choosing representatives term by term shows that $M_1$ is closed under
external countable sequences. Every real of $\VV[G]$ has a name of
hereditary size less than $\kappa$ and thus belongs to $M_1[G]$. Given
an external countable sequence of elements of $M_1[G]$, choose names in
$M_1$. In the ground model index the members of the set $M_1$ by
ordinals. Lemma~\ref{lem:fusion}(3) places the chosen names on a
ground-model countable list. The list belongs to $M_1$, and the
sequence of indices into it is coded by a real. Hence $M_1[G]$ is
closed under these countable sequences. The quotient factorization of
Section~\ref{sec:transfer} and the fusion reading in
Section~\ref{sec:reading} still apply. In particular, lifting the tail
address name in $M_1$ and taking an ultrapower representative produces
a labeling name $\dot X$ in $M_0$.

In Lemma~\ref{lem:reflect}, if there is no external witness, there is
none in $M_0[G]$ either. The tests concern actual name values at fixed
indices and membership in coded sets, and $L$ belongs to $M_0$. By the
truth lemma take $g\in G$ that forces this failure over $M_0$. Applying
$j$ gives the same contradiction. This suffices for the strongly Ramsey
case. Indeed, the stronger closure then gives fact (3) of
Section~\ref{sec:transfer}, since the ground-model enumeration of all
possible values has length less than $\kappa$ and belongs to $M_0$.
We give the remaining argument under just clauses (1)--(3).

\medskip
\noindent\emph{All measure-one sets used at a single step.}
If $\langle L_\xi:\xi<\kappa\rangle\in M_1$ is a sequence of subsets
of $\kappa$, its table also belongs to $M_0$. By (3),
$I=\{\xi:L_\xi\in\UU\}\in M_0$. Any family in $\VV[G]$ of at most
$\aleph_1$ indices from $I$ is bounded by some $\beta<\kappa$ since
$\kappa$ is still regular. Thus
\[
 \bigcap_{\xi\in I\cap\beta}L_\xi\in\UU
\]
provides the desired common subset. We must arrange for all sets used
at one step to come from a single such table.

In the recursion of Proposition~\ref{prop:select}, require at every
step that the entire sequence of active conditions and their protection
schedules belong to $M_1[G]$. The collection of ground-model test
sequences belongs to $V_\kappa$. Choose internally an enumeration with
unbounded repetitions, the schedules, and the initial sequence of
conditions. Record in a countable list all the decision rectangles and
their colors obtained during the fusion for Lemma~\ref{lem:read}(1).
This list and the codes for $J,K,\Phi$ belong to $M_1[G]$.

Fix one step. In $M_1[G]$, for all unfinished targets simultaneously
choose the finite covers, extensions $t$, and sets of assignments $W$
from the proof of Lemma~\ref{lem:add}. For rectangles requiring a color
constraint, ask only for containment in a recorded decision rectangle
whose color belongs to $D$. This suffices since the recorded rectangles
cover all pairs with distinct first addresses. These requirements can
all be expressed internally. We use the product Boolean inequalities
certified by the list only externally.

The step now uses a sequence in $M_1[G]$ of length at most $\omega_1$,
listing the parameters $t,F,m,W,C,D$ for the transfers. Choose a
$\PP$-name in $M_1$ for this sequence. Below a condition in $G$, use
an antichain for each entry to lift $t$ and decide the remaining finite
parameters. Such decisions are dense by the lifting argument in
fact (2) of Section~\ref{sec:transfer}. The combined antichains have at most
$\kappa$ entries in $M_1$. For each lift also allow every possible
stronger common initial segment $g\in\PP$. The total is still at most
$\kappa$. Compute $\kappa\setminus\bad$ for each entry by the formula
for the table $T$ above. This gives a table in $M_1$, padded to length
$\kappa$ if necessary.

The table may include entries for which the transfer hypothesis fails.
For each transfer actually chosen there is an entry corresponding to
an initial segment strengthened within $G$ to force the product
inequality. The proof of Lemma~\ref{lem:transfer} places the values of
these entries in $\UU$. The observation at the start of this step
therefore gives a common subset in $\UU$.

Once an actual vertex has been chosen, the successor extensions need
only preserve the designated splittings and satisfy the actual edge
constraints. Each target now has a witness in $M_1[G]$. Choosing
internally gives the entire next sequence. At a limit step, the
countably many preceding sequences form a sequence in $M_1[G]$ by the
closure proved above, so we can fuse internally. This maintains the
recursion requirement. The final selection takes place externally in
the original iteration, exactly as in Section~\ref{sec:tree}.
\end{proof}

\section{A coloring using every color at the same continuum size}\label{sec:other}

For completeness we give the opposite model by a standard
finite-condition construction, starting just from $\CH$.

\begin{proposition}\label{prop:opposite}
Assume $\CH$. Force with finite partial functions from $[\omega_2]^2$
to $\omega$, ordered by extension. Then in the extension
\[
 2^{\aleph_0}=\aleph_2,\qquad\omega_2\nrightarrow[\omega_1]^2_\omega .
\]
\end{proposition}

\begin{proof}
Call the forcing $\mathbb C$. Each condition involves a finite set of
vertices. In any uncountable family of conditions, thin to an
uncountable $\Delta$-system of these sets with a common root and then
make the partial functions on pairs from the root identical. The
remaining conditions are pairwise compatible. Hence $\mathbb C$ is ccc
and preserves cardinals.

The generic union is a total map $C:[\omega_2]^2\to\omega$. For
$\omega\le i<\omega_2$ the reals $\langle C(\{n,i\}):n<\omega\rangle$
are pairwise distinct, since for any two rows we can prescribe different
values at a fresh position. On the other hand, $\CH$ gives
$(\aleph_2)^{\aleph_0}=\aleph_2$, since every countable sequence in
$\omega_2$ is bounded and $(\aleph_1)^{\aleph_0}=\aleph_1$. Counting
nice names gives the asserted value of the continuum.

Suppose $p$ forces that $\dot A\subseteq\omega_2$ is uncountable and
fix $n<\omega$. Recursively choose distinct $i_\xi$ and conditions
$p_\xi\le p$ forcing $i_\xi\in\dot A$, for $\xi<\omega_1$. At each step
there are only countably many previous indices to avoid. Add $i_\xi$ to
the vertex set of $p_\xi$ and thin as above to a common root with
agreement on its pairs. Discard the finitely many terms whose selected
indices lie in the root. For any two remaining distinct indices
$\xi,\eta$ we have
\[
 p_\xi\cup p_\eta\cup\{(\{i_\xi,i_\eta\},n)\}\in\mathbb C,
\]
since the edge joining the two petals has not yet been colored. This
condition forces an edge of color $n$ on $\dot A$. The same argument
works below every extension of $p$, giving the required density.
\end{proof}

\subsection*{Relative independence}
Let $S$ denote $\omega_2\nrightarrow[\omega_1]^2_\omega$ and put
$T=\ZFC+(2^{\aleph_0}=\aleph_2)$. Theorem~\ref{thm:ramsey},
Proposition~\ref{prop:opposite}, and G\"odel's constructible universe
theorem give
\[
 \begin{aligned}
 &\Con(\ZFC+\text{there is a strongly Ramsey cardinal})\\
 &\qquad\Longrightarrow\quad
   \Con(T+S)\ \land\ \Con(T+\neg S).
 \end{aligned}
\]
The two models have the same continuum size and both satisfy $\neg\CH$.
Under the same consistency assumption, $S$ is therefore also independent
of $\ZFC+\neg\CH$.

\section*{Guide to the proof}
The measurable case ends in Section~\ref{sec:tree}.
Section~\ref{sec:weak} weakens the hypothesis separately. Four points
in the main argument merit particular attention.

\begin{itemize}
\item \emph{A common initial segment.} In Lemma~\ref{lem:simul},
\eqref{eq:proj} takes the meet of the projections before the next
protected split. This allows the later branches to share an earlier
condition. Only finite meets are used.
\item \emph{Actual edge colors.} Lemma~\ref{lem:transfer} fixes $L$
before the choice of $i$. The extension may depend on $i$ but must
work for every $\sigma\in W$ at once. The representative calculation
following the proof checks the order of the measure quantifiers.
\item \emph{Pairs subject to the two-color bound.} In
Lemma~\ref{lem:graphs}, \eqref{eq:history} controls the pairs that pass the
history test. In Lemma~\ref{lem:add}, failure prevents membership in
a common section, while success permits transfer of the constraint to
the actual color.
\item \emph{The uncountable set.} Proposition~\ref{prop:select} uses
one countable fusion for each target. The data and codes needed for
\eqref{eq:target} and \eqref{eq:edges} fit in a single bounded initial
extension. Lemma~\ref{lem:tests} then supplies a suitable ground-model
test sequence for each perfect tree at the next stage.
\end{itemize}

\section*{AI use and verification status}
The mathematical argument in the Chinese manuscript was generated
primarily by AI. OpenAI Codex translated the manuscript, edited the
English exposition, checked bibliographic details and prepared the
\LaTeX{} source. No part of this contribution has been checked and
understood by a human. This preprint has had no independent peer review
or proof-assistant verification.

\end{document}